\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,tabularx,longtable,enumitem,float}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{graphicx}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}

\newcommand{\mathscr}[1]{\mathfrak{#1}}
\newcommand{\Zp}{\mathbb Z_p}

\newcommand{\vp}{v_p}

\newcommand{\Ta}{\mathcal T}

\newcommand{\wt}{\mathcal W}

\newcommand{\markbox}[1]{\par\smallskip\noindent#1\par\smallskip}
\hypersetup{pdftitle={Cubic descent and exceptional weights for the companion to Apéry's sequence},pdfauthor={Santiago Pineda Montoya and Vedran Menđušić}}
\title[Cubic descent for the Apéry companion]{Cubic descent and exceptional weights for the companion to Apéry's sequence}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Santiago Pineda Montoya, Independent Researcher, Colombia}
\email{sapinedamoscience@gmail.com}
\urladdr{\href{https://orcid.org/0000-0001-5736-6634}{ORCID 0000-0001-5736-6634}}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\address{Vedran Men{\dj}u\v{s}i\'c, Independent Researcher, Croatia}
\date{}
\makeatletter
\def\@@and{and}

\let\OriginalAuthors\@setauthors
\def\@setauthors{\OriginalAuthors\par\nobreak\smallskip
  \centerline{\normalfont\small\itshape Research Manuscript}}
\makeatother
\begin{document}
\begin{abstract}
We study the rational solution of Apéry's recurrence for $\zeta(3)$ with initial values $0,1$. We prove a descent congruence to precision $3s$ at index $mp^s$ for $1\le m<p$. The first digit of the normalized difference is the product of a rational factor and a special value of a $p$-adic $L$-function. We vary two harmonic sums with a common weight and show that this digit depends affinely on the weight. For the individual atoms of the measure the precision is $2s$, a bound that is sharp already for $m=1$. For the companion to the Domb sequence we prove a quadratic bound by a modular argument.
\end{abstract}
\maketitle
\section{The first digit at every height}
Let $p\ge5$ be prime and let $1\le m<p$, $s\ge0$, $q=p^s$ and $n=mq$. Set $U_0=1$, $U_1=5$, $W_0=0$, $W_1=1$ and impose on both sequences the recurrence
\[
 n^3 V_n=(2n-1)(17n(n-1)+5)V_{n-1}-(n-1)^3V_{n-2}
 \qquad(n\ge2).
\]
Write $\omega$ for the Teichmüller character and put
\[
 R_{s,m}=p^{3s}W_{mp^s},\qquad I_p=2L_p(3,\omega^{-2})
 \equiv \frac1p\sum_{j=1}^{p-1} j^{-2}\pmod p.
\]
We justify the congruence and the interpolation convention in \S{}3. This is row $\gamma$ of \cite{PG11}. The case $m=s=1$ fixes the sign, since $-I_p\equiv \frac13\sum_{j=1}^{(p-1)/2}j^{-3}\pmod p$.

\begin{thm}\label{main}
For $s\ge1$ we have $R_{s,m}\in\Zp$ and
\[
 \frac{R_{s,m}-R_{s-1,m}}{p^{3s}}\equiv C_m I_p\pmod p .
\]
The formula for $C_m$ is given in \S{}6. The first three values are $-1,-159,-87359/8$.
\end{thm}
\markbox{\textbf{For $m=1$.} If $I_p$ is a unit, the valuation of each difference between successive heights is exactly $3s$. In the deformation of \S{}2 the digit of the quotient becomes $(-1+z/6)I_p$. Under the same unit hypothesis, at each positive height there is a unique weight $z_s\in\Zp$ at which the entire difference vanishes. These weights satisfy $z_s\equiv6\bmod p$ and form a convergent sequence.}

Height refers to the index in the recurrence. Weight modifies the arithmetic summand. Vanishing of a difference at a varying weight does not imply vanishing at weight zero.

\section{Partial fractions and the measure}
Write $H_j^{(d)}=\sum_{i=1}^j i^{-d}$, $H_j=H_j^{(1)}$ and
\[
 a_{n,k}=\binom nk^2\binom{n+k}k^2,\quad
 L_{n,k}=2H_k-H_{n+k}-H_{n-k},\quad b_{n,k}=a_{n,k}L_{n,k}.
\]
We use the classical identities of Nesterenko and Zudilin \cite[Lemmas 1--3]{zud}
\[
 U_n=\sum_{k=0}^n a_{n,k},\qquad
 6W_n=\sum_{k=0}^n\left(a_{n,k}H_k^{(3)}+b_{n,k}H_k^{(2)}\right).\tag{1}
\]
To specify the factors, in the decomposition
\[
 \frac1{t^2}\prod_{i=1}^n\left(\frac{t-i}{t+i}\right)^2
 =\sum_{k=0}^n\left(\frac{a_{n,k}}{(t+k)^2}+\frac{2b_{n,k}}{t+k}\right)
\]
the simple pole coefficient is computed by logarithmic differentiation. The coefficient of $t^{-2}$ at infinity gives
\[
 2\sum_{k=0}^n k b_{n,k}=U_n-1.\tag{2}
\]
Taking minus one half the sum of the derivatives at the positive integers gives $U_n\zeta(3)-6W_n$. Indeed, the coefficient of $\zeta(2)$ disappears because the term of order $t^{-1}$ at infinity vanishes and therefore $\sum b_{n,k}=0$. The rational term subtracted in this expression is given by (1) and starts with $0,6$, which explains the normalization.

For $j\ge1$ put $j^\circ=j/p^{\vp(j)}$. Let $[x]$ be the Dirac mass at $x$. Define the tails $A_n(j)=\sum_{k=j}^n a_{n,k}$ and $B_n(j)=\sum_{k=j}^n b_{n,k}$ and the measure
\[
 \nu_{s,m}=\frac{q^3}{6}\sum_{j=1}^{n}
 \left(\frac{A_n(j)}{j^3}+\frac{B_n(j)}{j^2}\right)[j^\circ].\tag{3}
\]
Its total mass is $R_{s,m}$. We work in the algebra $\Ta=\Zp\langle z\rangle$ of series whose coefficients are integral and tend to zero. Congruences in $\Ta$ hold coefficient by coefficient. The weight function is
\[
 \wt_{s,m}(z)=\int_{\Zp^\times}(x^{p-1})^z\,d\nu_{s,m}(x).
\]
We use $\exp(z\log(x^{p-1}))$. The measure also gives an Iwasawa series by integrating $(1+T)^{\log(x^{p-1})/\log(1+p)}$. Evaluating it at $T=(1+p)^z-1$ gives the preceding function.

\section{\texorpdfstring{Averages over units and the $L$-value}{Averages over units and the L-value}}
Put $f_d(x)=x^{-d}(x^{p-1})^z$ for $x\in\Zp^\times$ and
\[
 S_d(k)=\sum_{\substack{1\le j\le k\\ p\nmid j}} f_d(j).
\]
If $t=\vp(k)$ and $d=2,3$, then $S_d(k)\in p^t\Ta$. For $t>0$ the function preserves congruences modulo $p^t$ by the expansions of the logarithm and exponential. In each complete block choose an integer $g$ generating $\mathbb F_p^\times$. Multiplication by $g$ permutes the units and $f_d(g)-1$ is invertible since $d=2,3<p-1$. Thus the sum over the block vanishes modulo $p^t$.

\begin{lem}\label{average}
For every $k\ge1$ we have
\[
 \frac{S_2(k)}k\equiv I(z)\pmod {p^{\vp(k)}},\quad
 I(z)=(2-(p-1)z)L_p(3-(p-1)z,\omega^{-2})\in\Ta.
\]
Moreover $I(z)\equiv(1+z/2)I_p\bmod p$ in $\Ta$.
\end{lem}
\begin{proof}
If $t=\vp(k)>0$, group the $p$ blocks of length $k$ in $S_2(pk)$. In $f_2(j+ak)$ the linear term is $ak((p-1)z-2)f_3(j)$. Its sum is a multiple of $p^{2t+1}$ by the divisibility of $S_3(k)$ and of $\sum_{a=0}^{p-1}a$. The quadratic term gives the same divisibility by $\sum a^2\equiv0\bmod p$. For degrees $i\ge3$ it suffices that $it-\vp(i!)\ge2t+1$. It follows that $S_2(pk)/(pk)-S_2(k)/k\in p^t\Ta$.

The limit along $kp^v$ exists in $\Ta$. For a positive integer $z$ and $e=(p-1)z-2$, applying Faulhaber's formula to the whole interval and to the multiples of $p$ in it gives the limit $(1-p^{e-1})B_e$. By Kubota--Leopoldt interpolation \cite{kl} this is $-eL_p(1-e,\omega^{-2})$. Continuity gives equality on the disc, and the identity principle gives uniqueness of the series. This also proves independence of $k$. When $p\nmid k$, the stated congruence requires only integrality, which already holds for the finite average and its limit.

Modulo $p$ the average $S_2(p)/p$ is affine in $z$ because terms of degrees $i\ge2$ have valuation at least $i-\vp(i!)-1\ge1$. Its constant term is congruent to $I(0)=I_p$ modulo $p$. At $z=2/(p-1)$ the value is zero since $\omega^{-2}$ is nontrivial and the branch is regular. This gives the formula.
\end{proof}

\textbf{Convention.} At the integer $e$ above, twisting $\omega^{-2}$ by $\omega^{-e}$ gives the trivial character, and the Euler factor at $p$ is removed. This convention specifies the branch used here.

\section{Two estimates for the tails}
Henceforth $s\ge1$. We write $a_k,b_k,L_k$ at level $n$ and use primes for $n/p$. For $1\le k\le n$ and $t=\min(s,\vp(k))$,
\[
 \vp(a_k)\ge2(s-t),\qquad \vp(b_k)\ge s-2t.\tag{4}
\]
The first estimate uses $\binom nk=(n/k)\binom{n-1}{k-1}$. For the second, $q L_k$ is integral except possibly when $n+k\ge pq$. In that case $\binom{n+k}k$ gains an extra power from the carry at position $s$, which compensates for the denominator. In particular (3) is integral since $v_p(j)\le s$ and $v_p(b_k)\ge-s$ for every index in the tails. The same argument with $q=1$ gives integrality at height zero.

\begin{lem}\label{paired}
If $p\mid k$ with $k>0$, then
\[
 \vp(a_k-a'_{k/p})\ge4s-t,\qquad
 \vp(b_k-b'_{k/p}/p)\ge3s-t.
\]
For $k=cq$ with $1\le c\le m$, write $a_c^*=a_{m,c}$, $b_c^*=b_{m,c}$. Modulo $p$ we have
\[
 \frac{a_k-a'_{k/p}}{q^3}\equiv-2m^2 c a_c^* I_p,\qquad
 \frac{b_k-b'_{k/p}/p}{q^2}\equiv m^2(a_c^*-2c b_c^*) I_p.\tag{5}
\]
\end{lem}
\begin{proof}
Let $S_d^0$ denote the specialization of \S{}3 at $z=0$. Removing the factors divisible by $p$ leaves
\[
 \frac{a_k}{a'_{k/p}}=\prod_{\substack{i<k\\ i\ge1,\ p\nmid i}}(1-n^2/i^2)^2
 \equiv1-2n^2 S_2^0(k)\pmod{p^{4s}}.
\]
The relative gain is $2s+t$. For the harmonic factor,
\[
 L_k-L'_{k/p}/p=2S_1^0(k)-S_1^0(n+k)-S_1^0(n-k)
 =-\sum_{\substack{1\le i\le n\\p\nmid i}}\left(\frac1{i+k}+\frac1{i-k}\right).
\]
The last equality uses reflection on the negative part. Replacing $i$ by $n-i$ in the second summand leaves $n\sum^*_{i\le n}(i+k)^{-2}$ modulo $p^{3s}$, since the shifted sum of reciprocal cubes is zero modulo $q$. The shifted sum of reciprocal squares is also zero modulo $q$, since translation by $k\in p\mathbb Z$ permutes the units in each block of length $q$. Thus the harmonic difference is $0\bmod q^2$ and for $k=cq$ it is $m^2q^2 I_p\bmod p^{2s+1}$ by Lemma \ref{average}. In this last case, translation by $k$ leaves the sum of reciprocal squares unchanged modulo $p^{s+1}$, again by the sum of reciprocal cubes.

Let $\rho=a_k/a'_{k/p}$. The identity
\[
 b_k-b'_{k/p}/p=a_k(L_k-L'_{k/p}/p)+(\rho-1)b'_{k/p}/p
\]
allows us to use (4) even when $n+k\ge pq$. The two terms have valuations at least $4s-2t$ and $3s-t$, respectively. For $a_k-a'_{k/p}$ the bound is $2(s-t)+2s+t$. At $k=cq$, iterating these bounds gives $a'_{k/p}\equiv a_c^*$ and $(q/p)b'_{k/p}\equiv b_c^*\bmod p$. Substitution yields (5).
\end{proof}

\section{\texorpdfstring{Indices not divisible by $p$}{Indices not divisible by p}}
An asterisk on a sum in this section excludes multiples of $p$. For $0\le c<m$ let
\[
 F_c=\binom{m-1}c^2\binom{m+c}c^2,\qquad
 J_c=F_c(2H_c-H_{m+c}-H_{m-c-1}).
\]
If $m+c\ge p$, the factor $F_c$ is a multiple of $p^2$. Hence $J_c\in\Zp$.
\begin{lem}\label{unpaired}
If $p\mid j$, $1\le j\le n$ and $u=\vp(j)$, then
\[
 \vp\!\left(\sum_{k=j}^{n}{}^* a_k\right)\ge2s+u,\qquad
 \vp\!\left(\sum_{k=j}^{n}{}^* b_k\right)\ge s+u .
\]
In each block $cq<k<(c+1)q$ we have
\[
 q^{-3}\sum{}^* a_k\equiv m^2 F_c I_p,\qquad
 q^{-2}\sum{}^* b_k\equiv m^2 J_c I_p\pmod p.\tag{6}
\]
\end{lem}
\begin{proof}
Put $d=cq$ and $k=d+r$ with $1\le r<q$ and $p\nmid r$. Multiplying directly gives
\[
 a_k=\frac{n^2}{k^2}(1+n/k)^2 V_c
 \prod_{d<i<k}(1-n^2/i^2)^2,\qquad
 V_c=\prod_{i=1}^{d}(1-n^2/i^2)^2.
\]
Here $V_c=\binom{n-1}d^2\binom{n+d}d^2\equiv F_c\bmod p$ by Lucas's theorem, and $p^2\mid V_c$ if $m+c\ge p$. Within the block, $V_c qL_k$ is integral.

Consider an interval between consecutive multiples of $p^u$ lying in the closure of this block. Dividing $a_k$ by $n^2$ and $b_k$ by $n^2/q$ gives $k^{-2}$ times an integral factor. This factor is constant modulo $p^{s-v+1}$ in each subinterval between consecutive multiples of $p^v$ for $1\le v\le u$. Indeed, the products change by factors $1+O(p^{2(s-v+1)})$, and differences of $qL_k$ involve only denominators of valuation less than $v$. The factor $(1+n/k)^2$ is $1\bmod p^s$.

The sum weighted by $k^{-2}$ is therefore zero modulo $p^u$. To see this, approximate the factor by a constant on the whole interval and then at each successive level of subdivision into $p$ parts. The initial constant contributes $p^u$ by \S{}3. In passing from length $p^v$ to $p^{v-1}$ the correction contributes at least $(s-v+1)+(v-1)=s$ powers. Adding intervals proves both bounds.

To gain the extra digit on the whole block, compute the two sums normalized by $n^2$ and $n^2/q$ modulo $p^{s+1}$. We may omit the product over $d<i<k$. Indeed, its difference from one is a sum of increments at $i$, each of valuation at least $2(s-\vp(i))$. In the tail $i<k<d+q$, the sum of $k^{-2}$ with the remaining factor has valuation at least $\vp(i)$ by the preceding partition argument. Each increment thus contributes at least $s+1$ powers.

We may also omit $(1+n/k)^2$. Its linear term multiplies a sum of reciprocal cubes by a factor constant modulo $p$ and by $2n$. It remains to evaluate $V_c qL_k$ in the second sum. At unit indices in the block we have
\[
 L_k=L_d+\frac1{n-d}
 +\sum_{d<i<d+q}\left[
 \left(\frac2i-\frac1{n+i}\right)\mathbf1_{k\ge i}
 +\frac1{n-i}\mathbf1_{k>i}\right].
\]
For $p\mid i$ the two indicators coincide. The combined coefficient is $2/i-1/(n+i)+1/(n-i)$, equal to $2n^2/(i(n^2-i^2))$, of valuation $2s-3\vp(i)\ge s-2\vp(i)$. Multiplying by $q$ and summing the tail of $k^{-2}$ gives $2s-\vp(i)\ge s+1$ powers. For $p\nmid i$ the expression in square brackets reduces to $\mathbf1_{k=i}/i$ modulo $p$, and its weighted sum again vanishes by the cubic sum.

Finally $V_c q(L_d+1/(n-d))\equiv J_c\bmod p$ by separating the indices divisible by $q$ in the harmonic sums. If $m+c\ge p$, both sides vanish modulo $p$ because of the carry. Using $q^{-1}\sum^* k^{-2}\equiv I_p\bmod p$ on the block, by taking the difference of two averages from Lemma \ref{average}, gives (6).
\end{proof}
\section{The rational factor}
Put $F_m=J_m=0$. For $1\le c\le m$ define
\[
 P_c=m^2(F_c-2ca_c^*),\qquad Q_c=m^2(a_c^*-2cb_c^*+J_c).
\]
The factor announced at the outset is
\[
 \boxed{\displaystyle C_m=\frac{U_m-1}{12}+
 \frac16\sum_{c=1}^m\left(P_c H_c^{(3)}+Q_c H_c^{(2)}\right).}\tag{7}
\]
All quantities are $p$-integral, even for $2m\ge p$. The terms $F_c,J_c$ come from the interior of the block and the other two from its left endpoint.

\section{Proof of descent in the weight variable}
\begin{thm}\label{weight3}
In the algebra of integral measures on $\Zp^\times$ we have $\nu_{s,m}-\nu_{s-1,m}\in p^{2s}\Zp[[\Zp^\times]]$. In the algebra of restricted power series,
\[
 D_{s,m}(z)=\frac{\wt_{s,m}(z)-\wt_{s-1,m}(z)}{p^{3s}}\in\Ta,\qquad
 D_{s,m}(z)\equiv I_p\left(C_m+\frac{U_m-1}{24}z\right)\pmod p.\tag{8}
\]
\end{thm}
\begin{proof}
In (3) separate the indices $j$ divisible by $p$ and pair them with $j/p$ at the preceding height. After removing $q^3/6$, the coefficient of the difference is
\[
 \frac{A_n(j)-A_{n/p}(j/p)}{j^3}
 +\frac{B_n(j)-B_{n/p}(j/p)/p}{j^2}.
\]
By Lemmas \ref{paired} and \ref{unpaired} the numerators have valuations at least $2s+u,s+u$, respectively, where $u=\vp(j)$. Indeed, the bounds for paired terms are at least $3s,2s$ and those for units are $2s+u,s+u$. After dividing by the powers of $j$ at least $2(s-u)$ and $s-u$ digits remain. The expression is integral and vanishes modulo $p$ if $u<s$. If $j=dq$, sum (5) and (6) over $c\ge d$. The weight of $d$ is one modulo $p$. Summing over $d$ gives the sum in (7) multiplied by $I_p$, including the factor $1/6$.

For $p\nmid j$ each mass contains at least $2s$ powers by (4). This proves the bound for measures. After evaluating the weight, the contribution to the quotient in (8) is
\[
 G_{s,m}(z)=\frac16\sum_{k=1}^n\bigl(a_k S_3(k)+b_k S_2(k)\bigr).
\]
By (4) the first summand has valuation at least $2s-t\ge s$. By Lemma \ref{average}, the valuation of $b_k(S_2(k)-kI(z))$ is at least $s-2t+2t=s$. Thus by (2),
\[
 G_{s,m}(z)\equiv\frac{U_n-1}{12}I(z)\pmod{p^s}.\tag{9}
\]
Finally $U_n\equiv U_m\bmod p$ by Lucas's theorem. Substituting the affine reduction of $I(z)$ proves (8). At $z=0$ we recover Theorem \ref{main}.
\end{proof}

\textbf{Sharpness of the precision for the measure.} For $m=1$ the atom $q-1$ does not occur at height $s-1$. At height $s$ only $j=q-1$ contributes. Its coefficient divided by $q^2$ is $1/3\bmod p$, since $qb_{q,q}\equiv b_{1,1}=2$ and $qb_{q,q-1}\equiv0$. A sufficiently small residue class isolates this atom from the others.

\section{Lifting the roots and the limit of the contribution from units}
\begin{cor}
If $I_p(U_m-1)$ is a unit, at each height $s\ge1$ there is a unique $z_{s,m}\in\Zp$ such that $\wt_{s,m}(z_{s,m})=\wt_{s-1,m}(z_{s,m})$. Moreover,
\[
 z_{s,m}\equiv-\frac{24C_m}{U_m-1}\pmod p,\qquad
 \vp(\wt_{s,m}(z)-\wt_{s-1,m}(z))=3s+\vp(z-z_{s,m}).
\]
\end{cor}
\begin{proof}
By (8) the divided difference of $D_{s,m}$ reduces to a nonzero constant throughout the disc. Lift the unique residual root one digit at a time and compare values with the value at that root.
\end{proof}
By the integrality in (8), even without the hypothesis of the corollary, the weight functions $\wt_{s,m}$ have a limit in $\Ta$ with error in $p^{3s+3}\Ta$ at height $s$. If the slope factor vanishes, (8) still holds as a congruence. It then gives no simple-root conclusion.

By (5) and the bounds of Lemma \ref{unpaired}, summing over all positive blocks and the initial block gives $U_{mp^s}\equiv U_{mp^{s-1}}\bmod p^{3s}$. This is also a classical case of \cite{oss}. If $U_{\infty,m}$ denotes the limit, (9) gives the identity of functions
\[
 \lim_{s\to\infty}G_{s,m}(z)=
 \frac{U_{\infty,m}-1}{12}(2-(p-1)z)
 L_p(3-(p-1)z,\omega^{-2}).
\]
Here we have taken the limit only for the contribution with $p\nmid j$. The indices divisible by $p$ already affect the first digit of the total difference.

\textbf{Example.} For $m=1$, the residues of the roots modulo $p^5$ obtained by lifting in the sum (3) are
\begin{center}
\begin{tabular}{rrrrrr}\toprule
$p$&$I_p\bmod p$&$s=1$&$s=2$&$s=3$&$s=4$\\\midrule
5&4&211&2256&2131&2131\\
7&2&1280&9659&12060&\\
11&10&66105&72639&&\\
13&12&100379&224932&&\\\bottomrule
\end{tabular}
\end{center}

\section{Convergence of the weights}
\begin{thm}
For $h\ge1$ and $s\ge3h$ the reduction of $D_{s,m}$ modulo $p^h$ in $\Ta$ is independent of $s$. Thus $D_{s,m}$ converges and, under the hypothesis of the corollary, the weights $z_{s,m}$ converge with error of valuation at least $\lfloor s/3\rfloor$.
\end{thm}

\begin{proof}
Fix $h$ and put $P=p^{s-h}$. By (9) and the scalar congruence, $G_{s,m}$ is already stable modulo $p^h$. In the paired part of \S{}7 only the indices $j$ with $\vp(j)>s-h$ matter, since each contribution has valuation at least $s-\vp(j)$. These indices are $j=eP$ with $1\le e\le mp^h$ and $p\mid e$. Both $q/j=p^h/e$ and $j^\circ=e^\circ$ are fixed. The factors multiplying the normalized tails are $(q/j)^3$ and $(q/j)^2$, both integral in $\Zp$. It suffices to show that the two tails of differences in \S{}7, divided respectively by $q^3,q^2$, stabilize modulo $p^h$ for these $j$.

\textbf{Paired terms.} By Lemma \ref{paired} the indices $k$ with $p\mid k$ and $\vp(k)<s-h$ disappear after division. At each $k=cP>0$ the quantities $a_k,qb_k$ are stable modulo $p^{2h}$, also when compared with $a'_{k/p},(q/p)b'_{k/p}$, by the same lemma. By Lemma \ref{average},
\[
 S_2^0(k)/q\equiv (c/p^h) I_p\pmod {p^{s-2h}}.
\]
To compute the normalized change with denominator $q^3$, subtract one from the ratio of the $a$ coefficients in \S{}4 and then divide. This gives $-2m^2 S_2^0(k)/q$ modulo $p^h$. Its valuation is at least $-h$, so the preceding $2h$ digits suffice. For $b$ we also use
\[
 (L_k-L'_{k/p}/p)/q^2\equiv m^2 I_p\pmod{p^h}.
\]
Indeed, in the translated sum of \S{}4 the linear term of the translation by $k$ contributes $2s-h$ powers by the cubic sum and the others at least $2s-2h$. Normalization costs at most $s$ powers. This proves stability of the two terms.

\textbf{Blocks of units.} For $d<k<d+P$ with $d=cP<n$ let $V(d)=\prod_{i=1}^d(1-n^2/i^2)^2$ and $J(d)=V(d)q(L_d+1/(n-d))$. These are $p$-adic integers and are stable modulo $p^{2h}$ as $s$ varies. Indeed, removing the units changes the product by a factor $1+O(p^{2s})$ and the scaled harmonic sums by $O(p^s)$. The possible loss of one power in $qL_d$ is absorbed by $V(d)$ as in \S{}5. We claim that
\[
 \left(\frac{\sum^* a_k}{q^3},\,\frac{\sum^* b_k}{q^2}\right)
 \equiv m^2\big(V(d),J(d)\big)\,\frac{I_p}{p^h}\pmod{p^h} .
\]
Repeat the computation of (6) with the sums before division by $q$, now modulo $p^{s+h}$. The increments of the product at $i$ and of the harmonic sums with $p\mid i$ contribute at least $2s-\vp(i)>s+h$ since $\vp(i)<s-h$. At unit indices the expression in square brackets in \S{}5 is $\mathbf1_{k=i}/i$ modulo $p^s$. Its weighted sum contains the factor $q$ and a cubic sum divisible by $P$. The linear term $2n/k$ also drops out because the remaining weight on $k^{-2}$ is constant modulo $p^h$ within the block. Finally $\sum^* k^{-2}/q\equiv I_p/p^h\bmod p^{s-2h}$ by Lemma \ref{average}. This proves the claim.

The number of blocks and indices of the form $cP$ is fixed. Summing them from $eP$ onwards gives stability of both tails and of $D_{s,m}$. The divided difference in the corollary is a unit, so congruence of the functions implies congruence of their roots.
\end{proof}
\section{A bound for the Domb companion}
Let $D_0=1$, $D_1=4$, $Y_0=0$, $Y_1=1$ and impose on both sequences the recurrence
\[
 n^3V_n=(2n-1)(10n(n-1)+4)V_{n-1}-64(n-1)^3V_{n-2}.
\]
\begin{thm}
We have $p^{3s}Y_{mp^s}-p^{3s-3}Y_{mp^{s-1}}\in p^{2s}\Zp$ for $s\ge1$.
\end{thm}
\begin{proof}
In this section $x=e^{2\pi i\tau}$, $\eta_j=\eta(j\tau)$ and $\delta=x\,d/dx$. We use the parametrization and Eichler integral of \cite[\S{}3]{domb},
\[
 t=-\left(\frac{\eta_2\eta_6}{\eta_1\eta_3}\right)^6,\quad
 A=\sum D_n t^n=\frac{\eta_1^4\eta_3^4}{\eta_2^2\eta_6^2},\quad
 \sum Y_n t^n=-A\sum_{j\ge1}g_j x^j/j^3,
\]
where $\sum g_jx^j=(E_4(\tau)-E_4(2\tau)-9E_4(3\tau)+9E_4(6\tau))/240$ with $E_4=1+240\sum\sigma_3(j)x^j$. Also
\[
 M=A\,\delta t/t=
 \big(2E_4(\tau)-32E_4(2\tau)-18E_4(3\tau)+288E_4(6\tau)\big)/240.
\]
Indeed, both sides are holomorphic forms of weight four for $\Gamma_0(6)$ since $t$ is a modular unit. By Sturm's bound it suffices to compare through degree four. With $h=-x/t$ and $K(N,k)=[x^k]h^NM$, changing variables in the residue gives
\[
 K(N,N)=(-1)^N D_N,\qquad
 (-1)^{N+1}Y_N=\sum_{j=1}^N(g_j/j^3)K(N,N-j).
\]
For $p\mid N,k$ and $b=\min(\vp(N),\vp(k))$ we have
\[
 K(N,k)\equiv K(N/p,k/p)\pmod{p^{2b}}.\tag{10}
\]
We apply the diagonal argument of \cite{PG10}. To verify the diagonal hypothesis here we use the Domb formula
\[
 D_N=\sum_{i=0}^N\binom Ni^2\binom{2i}i\binom{2N-2i}{N-i}.
\]
It follows by grouping the four variables into two pairs in the Domb constant term of \cite{PG11} and applying Vandermonde's identity to each pair. Let $a=\vp(N)>0$. The unit indices contribute multiples of $p^{2a}$ by $\binom Ni=(N/i)\binom{N-1}{i-1}$. For $p\mid i$, including the endpoints, let $r=\min(a,\vp(i))$ with $\vp(0)=+\infty$. The ratio of each binomial coefficient to the corresponding one with arguments divided by $p$ is $1\bmod p^{3r}$ by Jacobsthal's congruence \cite[Lemma 2.1]{oss}, or one in the trivial case. The squared binomial coefficient selecting the index contributes another $2(a-r)$ digits, so the difference has valuation at least $2a+r$. Thus $D_N\equiv D_{N/p}\bmod p^{2a}$. For $k=0$ in (10) both values are one. The coefficients of $M$ and $g$ satisfy $c_j-c_{j/p}\in p^{3\vp(j)}\Zp$ for $p\mid j$ by the formula for $\sigma_3$.

Put $J=h(x^p)^{N/p}$, let $C=\delta^{-1}(M-M(x^p))$ have zero constant term and set
\[
 L=\frac Mp\log\left(\frac{h^p}{h(x^p)}\right)-C(\delta h/h)(x^p).
\]

We have $\vp([x^j]C)\ge\vp(j)$, the series $L$ is integral with zero constant term, and $\vp([x^j]J)\ge\vp(N)-\vp(j)$ for $j>0$ by differentiation. Since $h^p/h(x^p)\in1+p x\Zp[[x]]$, the logarithm divided by $p$ is integral. Expanding $h^N$ to first order and using $\delta J=NJ(\delta h/h)(x^p)$, we find that the difference in (10) is
\[
 k[x^k]JC+N[x^k]JL\pmod{p^{2\vp(N)}}.
\]
The first term is a multiple of $p^{2b}$, since for $0<j<k$ with $\vp(j)<b$ we have $\vp(k-j)=\vp(j)$. To prove $\vp([x^k]L)\ge\vp(k)$ by induction it suffices to consider $p\mid k$. Taking $N=k$, the diagonal gives $[x^k]JL\equiv0\bmod p^{\vp(k)}$. The terms with index of $L$ less than $k$ vanish by induction using the same estimate as for $JC$. Since $J(0)=1$, the induction step follows. The estimate for $JL$ proves (10).

In the coefficient extraction for $N=mp^s$ the unit indices already contribute $p^{3s}$ after normalization. At $j=pi$ with $u=\vp(j)\le s$, the difference in $g$ contributes $3u$ powers and that in $K$ at least $2u$. The factor $p^{3s}/j^3$ contributes $3s-3u$, giving the bound $3s-u\ge2s$. The signs at the two levels agree.
\end{proof}
\section{Certificates and scope}
Run \texttt{python certificados.py} with Python 3.9 or later. The checks compare the harmonic values with the recurrence scaled by $(n!)^3$ and test the individual masses, formula (8) at $z=-1,0,1,3$ and the contribution in (9) by finite averages. We used $p=5,7,11,13,17,19$ with respective maximum heights $4,3,2,2,2,2$ and all $1\le m<p$ satisfying $mp^s\le3000$. This gave 130 differences per row and 520 weight tests. All 130 Domb differences were even divisible by $p^{3s}$. The proof above gives $2s$ by the diagonal argument. The exponent $3s$ requires further modular information and is treated in the supplement \cite{sup}. For the interpretation of the source and the primitive see \cite{PG15,PG18}.

The rational representation (1), descent for the integer sequence and the modular parametrizations have the precedents cited above. For comparison with descent for logarithmic columns and reduction of second solutions see \cite{log}. Formulas (5)--(9) distinguish the full measure, its evaluation in the weight variable and the contribution from units. The deformation of Cooper's companion sequences in \cite{PG14} uses the same averages with different combinations of harmonic sums.

\section*{Code and reproducibility}
The manuscript, its LaTeX source and the accompanying computational material are archived together at Zenodo, DOI \href{https://doi.org/10.5281/zenodo.25935075}{10.5281/zenodo.25935075}. The archive README lists the scripts and gives the commands for reproducing the checks.

\end{document}